\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={The local converse problem for split groups and conjugacy of finite images},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\WF}{W_F}

\newcommand{\der}{\mathrm{der}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\PU}{\mathrm{PU}}

\newcommand{\ad}{\mathrm{ad}}
\newcommand{\abg}{\Gamma^{\mathrm{ab}}}
\newcommand{\bG}{\widehat G}
\newcommand{\mK}{\mathcal K}
\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Ch}{Ch}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries The local converse problem for split groups\\and conjugacy of finite images\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We answer both questions in Matringe's Remark 7.5. Over every nonarchimedean local field, every unacceptable connected reductive dual group admits two inequivalent generic parameters with identical twisted gamma factors for all representations and all twists. The parameters have trivial monodromy and factor on the dual side through a finite split metacyclic quotient, tame in odd residue characteristic. We also classify element-conjugate homomorphisms with source of order prime to the Weyl group order. The only failures of simultaneous conjugacy come from rank two quotients at \(5\) in type \(F_4\) and at \(11\) or \(13\) in type \(E_8\). Under the corresponding condition on the component group, a fixed generic parameter is determined by finitely many one-sided tests at zero using only character twists. For every compact connected Lie group and every odd prime \(p\) we classify when the Chern subring is \(F\)-isomorphic to cohomology. This holds precisely when element-conjugacy implies conjugacy on all finite \(p\)-groups.

\section{The two conjugacy problems}\label{intro}

Two homomorphisms \(f,g\colon\Gamma\to K\) are \emph{element-conjugate} if, for each \(x\in\Gamma\), the elements \(f(x)\) and \(g(x)\) are conjugate in \(K\). They are \emph{conjugate} if a single element of \(K\) works for all \(x\). A group \(K\) is \emph{acceptable} if the two conditions agree for every finite \(\Gamma\). We use the compact or complex reductive version of this definition as appropriate.

Let \(F\) be a nonarchimedean local field with residue field of size \(q\), and let \(\WF\) be its Weil group. For a split connected reductive group \(G\) over \(F\), write \(\bG\) for its complex dual and \(K\) for a maximal compact subgroup of \(\bG\). The split case of the local converse problem in \cite[Conjecture 6.1(a)]{M} asks when a generic parameter is determined by all the factors
\begin{equation}\label{factors}
          \gamma(s,(r\circ\varphi)\otimes\tau,\psi).
\end{equation}
Here \(\psi\) is a fixed nontrivial additive character of \(F\), \(r\) runs over the irreducible representations of the \(L\)-group in the sense of \cite{M}, and \(\tau\) runs over the irreducible Weil--Deligne representations. We use the parameter definition of genericity, namely regularity of the adjoint \(L\)-factor at \(s=1\).

Matringe proved the assertion for acceptable dual groups. For an unacceptable dual group the difficulty is already present with zero monodromy. Two finite-image maps \(\WF\to\bG\) that are conjugate on every element have identical characters in every representation. All the factors in \eqref{factors} then agree. An abstract counterexample to acceptability gives such maps only if its source is available as a quotient of \(\WF\). For instance, the construction for even special orthogonal groups in \cite[Proposition 7.3]{M} uses two independent characters of order four. Over \(\Q_3\) only one independent direction of order four is available in the abelianization.

\begin{theorem}\label{local}
Fix any nonarchimedean local field \(F\). For any connected complex reductive group \(\bG\), the following conditions are equivalent.
\begin{enumerate}
\item Its maximal compact subgroup \(K\) has derived group a direct product of groups on the list
\begin{equation}\label{list}
              \SU(n),\quad\Sp(n),\quad\SO(2n+1),\quad G_2,\quad\SO(4).
\end{equation}
\item Element-conjugate continuous semisimple maps \(\WF\to\bG\) are conjugate.
\item For the split group with dual \(\bG\), the factors \eqref{factors} determine every generic parameter up to equivalence.
\end{enumerate}
When the first condition fails, a single pair witnessing both failures can be chosen with trivial Deligne part and with finite image in \(K\). The two maps factor through the same finite split metacyclic quotient. The quotient can be chosen tame for \(q\) odd, and abelian whenever \(4\mid q-1\) or \(q\) is even.
\end{theorem}

The new direction gives the examples over \emph{every} \(F\) requested in \cite[Remark 7.5]{M}. In particular one fixed local Weil group suffices to test acceptability for all connected complex reductive groups. Yu's classification \cite[Theorem 1.1]{Y} and Matringe's Theorems 4.2, 5.3 and 6.3 give the positive direction. We use the central quotients and the reductions to smaller groups in Yu's proof. Chenevier and Gan already constructed unacceptable maps to \(\Spin(7)\) over every \(p\)-adic field, even with arbitrarily large finite image \cite[Proposition 8.3]{CG}. Our construction for that group serves also for the larger spin groups.

Here is the source of the extra flexibility. For \(q\equiv3\pmod4\), arithmetic Frobenius inverts a tame inertia quotient of order four. On a real plane let inertia act by a quarter-turn and Frobenius by a reflection. Use this plane twice and add an unramified plane on which Frobenius acts by a quarter-turn. Every element has a real eigenvalue, from a reflection at odd degree and from the last plane at even degree. This allows orientation reversal element by element. The common orthogonal centralizer preserves orientation. For a central quotient of several groups the same idea needs a refinement. The lifted tame relations must have a common central error, while the signs needed for conjugacy must be incompatible. Section~\ref{blocks} gives three two-dimensional blocks with exactly these properties.

\subsection{Orders prime to the Weyl group order}

We next impose a restriction on the source. Let \(K\) be any compact connected Lie group with Weyl group \(W\). Say that \(K\) has a given type if its root system has an irreducible component of that type. Define
\[
 \mathcal E(K)=
 \bigcup_{\substack{R\text{ a component}\\\text{of the root system}}} E(R),
 \quad E(F_4)=\{5\},\quad E(E_8)=\{11,13\},
 \quad E(R)=\varnothing\ \text{otherwise}.
\]
We write \(C_d\) for a cyclic group of order \(d\).

\begin{theorem}\label{prime}
Suppose that \(\Gamma\) is finite and \(\gcd(|\Gamma|,|W|)=1\). There are element-conjugate, nonconjugate homomorphisms \(\Gamma\to K\) if and only if \(\Gamma\) surjects onto \(C_p^2\) for some \(p\in\mathcal E(K)\). The same criterion holds for the complexification of \(K\).
\end{theorem}

In particular one must also exclude primes dividing the order of a different component of \(W\) when applying the following corollary.

\begin{corollary}\label{field}
Among maps \(\WF\to\bG\) of finite image of order prime to \(|W|\), an element-conjugate, nonconjugate pair exists exactly when
\[
       p\mid q(q-1),\qquad p\nmid |W|,\qquad p\in\mathcal E(K)
\]
for some prime \(p\). Such a pair can have common image isomorphic to \(C_p^2\).
\end{corollary}

For example, in type \(E_8\) there is such a pair over \(\Q_{13}\), and there is none over \(\Q_{17}\). Theorem~\ref{local} gives counterexamples over both fields if the order restriction is removed.

Section~\ref{tests} extends the positive result to infinite images under an order condition on the group of components. For a fixed generic parameter we need only the orders at zero of certain twists by characters occurring in its dual representations, taken contragrediently. It even suffices to bound those orders from below.

Wolf \cite[Corollary 1]{Wolf} proved that every finite subgroup of order prime to \(|W|\) is toral. The remaining problem is to replace a family of Weyl elements by a single one. The proof of Theorem~\ref{prime} reduces arbitrary finite sources to vector spaces, including a step that aligns successive powers of \(p\). The difficulty on a vector space is that a polynomial can vanish at every rational point without being zero. Matching orbits of weights as multisets recovers polynomial identities in all degrees. After fixing one common value of the maps we can match each slice of an orbit separately. We give a finite verification for four small positive cases and short lists of reflections for the three counterexamples. Section~\ref{apps} applies the classification to the cyclic kernel of \cite[Proposition 6.6]{X}.

\subsection{The Chern subring at every odd prime}

Write \(D=K_{\der}\) and let \(\Delta\) be the kernel of its simply connected covering. Let \(\Ch(K)\subset H^*(BK;\F_p)\) be the subring generated by the Chern classes of complex representations. For this inclusion, an \(F\)-isomorphism means that for each cohomology class some \(p\)-power of it belongs to the subring. We can drop the coprimality hypothesis altogether for the following question.

\begin{theorem}\label{odd}
For every compact connected Lie group \(K\) and every odd prime \(p\) the following conditions are equivalent.
\begin{enumerate}
\item The inclusion of \(\Ch(K)\) is an \(F\)-isomorphism.
\item Every pair of element-conjugate maps to \(K\) from a finite \(p\)-group is conjugate.
\item We have \(p\nmid|\Delta|\), and no component of \(K\) occurs at its indicated prime in the following table.
\[
\begin{array}{c|l}
    \text{type}&\text{excluded odd primes}\\ \hline
    D_n\ (n\ge4)& p<n\\
    F_4&3,5\\
    E_6&3,5\\
    E_7&3,5,7\\
    E_8&3,5,7,11,13
\end{array}
\]
\end{enumerate}
Whenever these conditions fail, an elementary abelian source of rank two witnesses failure, with one exception. If the only obstruction is \(F_4\) at \(3\), the least such rank is three.
\end{theorem}

Green and Leary \cite[Corollary 7.3]{GL} reduce the first condition to conjugacy on elementary abelian groups. Kameko and Yagita \cite[Theorem 1.1]{KY} obtained failures for \(\PU(p)\), for \(F_4,E_6,E_7,E_8\) at \(3\) and for \(E_8\) at \(5\), using powers of explicit cohomology classes. The table includes failures even at primes away from homological torsion. Section~\ref{oddproof} proves the equivalence and the rank assertion. In type \(D_n\) the dividing line comes from the minimum number of kernels of nonzero linear forms needed to cover a plane.

\section{Finite quotients of the Weil group}\label{quotients}

We work with compact groups. Any finite subgroup of a connected complex reductive group lies in a maximal compact subgroup. Two maps with values in the same maximal compact subgroup are conjugate in the complex group precisely when they are conjugate in the compact group. Indeed, in a faithful unitary realization of the compact form, the positive part of the polar decomposition of an intertwiner commutes with the first image, and the unitary part belongs to the compact form. Conjugacy on the derived subgroup of a compact connected group is unchanged on passing to the ambient group, since the connected center and the derived subgroup generate it.

\subsection{The two generators}
We recall the following consequences of local reciprocity and the presentation of the tame Weil group \cite{Se,NSW}. We always write \(T\) for an inertia generator of the quotient and \(P\) for the image of a lift of arithmetic Frobenius. A change of lift in an abelian quotient lets us take \(P\) in the second factor below.

\begin{lemma}\label{sources}
The following groups are continuous quotients of \(\WF\).
\begin{enumerate}
\item For any positive integer \(m\), we have \(C_2\times C_m\), with \(P\) generating \(C_m\).
\item If \(q\) is even or \(q\equiv1\pmod4\), we have \(C_4\times C_8\).
\item If \(q\equiv3\pmod4\), put \(e=v_2(q+1)\). We have
\[
 L_q=\langle T,P\mid T^{2^{e+1}}=P^8=1,\quad PTP^{-1}=T^q\rangle
        \simeq C_{2^{e+1}}\rtimes C_8.
\]
\end{enumerate}
All these quotients are tame when \(q\) is odd.
\end{lemma}

\begin{proof}
The uniformizer gives the second cyclic factor in the abelian cases. For odd \(q\) use the cyclic residue group on units. If \(q\) is even and \(F\) has characteristic zero, the principal units have a free \(\Z_2\)-summand of positive rank. In equal characteristic two, the principal units modulo the third unit group have exponent four and \(1+\pi\) has order four for any uniformizer \(\pi\). These groups give a quotient \(C_4\). Finally the tame relation is \(PTP^{-1}=T^q\), and \(2^{e+1}\mid q^2-1\) in the last case.
\end{proof}

Use the second quotient of Lemma~\ref{sources} in case \(+\) and the third in case \(-\), the cases being specified by the conditions there. Both are generated by \(T,P\). Write their elements as \(T^aP^b\).

\subsection{Passage through a Levi subgroup}

A centralizer argument for abstract sources may adjoin a large independent abelian group to enforce a prescribed centralizer \cite[Lemma 2.3]{Y}. On a local Weil group it suffices to change the image of Frobenius.

\begin{lemma}\label{levi}
Let \(A\) be a torus of a compact connected group \(K\), and let \(D\) be the derived group of \(Z_K(A)\). Suppose that \(D\) has a pair of element-conjugate, nonconjugate maps from one of the finite quotients above. Then \(K\) has such a pair from a quotient of the same form with the order of \(P\) multiplied by an integer prime to the order of the original quotient. This operation preserves tameness and preserves abelianity.
\end{lemma}

\begin{proof}
Choose a maximal torus \(S\supset A\). There exists \(t\in A\) of prime order \(\ell\) prime to the old quotient order with \(Z_K(t)=Z_K(A)\), unless \(A=1\), when no change is needed. Indeed for each \(w\in W(K,S)\) not fixing \(A\) pointwise, the subgroup of \(A[\ell]\) fixed by \(w\) is proper for every sufficiently large \(\ell\). This follows by reducing the nonzero lattice map \(w-1\) on the cocharacters of \(A\). Finitely many such proper subspaces do not cover \(A[\ell]\) for large \(\ell\). For a point outside their union, every root vanishing on \(t\) vanishes on \(A\) by its reflection. The connected centralizers therefore agree. Every component of \(Z_K(t)\) meets the normalizer of \(S\), by conjugacy of maximal tori in \(Z_K(t)^\circ\), which proves the equality.

Inflate the two maps to \(\WF\) and multiply both by \(t^{\deg(w)}\) at \(w\). All conjugators in \(D\) still work element by element. A common conjugator would centralize \(t\), by taking an old-order power of \(P\). Since \(Z_K(A)=A_0D\) with \(A_0\) its connected center, conjugation there acts on \(D\) through \(D\). This is impossible. The new cyclic factor is unramified and independent by coprimality, so it combines with \(\langle P\rangle\) as claimed.
\end{proof}

We shall also use the following observation. In a product \(\prod K_i\) modulo a central subgroup \(Z\), the subgroup supported on an index set \(I\) is
\((\prod_{i\in I} K_i)/(Z\cap\prod_{i\in I}K_i)\). Every conjugation of this subgroup induced from the ambient group is inner on it, by projection to the coordinates in \(I\).

\section{Central relations in small blocks}\label{blocks}

We give the constructions needed for arbitrary central quotients. The point of using pairs of matrices in the covering groups is that their failure to satisfy the tame relation is visible before taking the quotient.

\subsection{An odd central prime}

Suppose a central subgroup of a product of special unitary groups contains an element \(z\) of order an odd prime \(p\). Restrict to its support. Write the components as \(\omega^{s_i}I\) with \(\omega=\exp(2\pi i/p)\) and \(s_i\ne0\bmod p\). Each dimension is divisible by \(p\). On successive blocks of size \(p\) in the \(i\)-th factor use the following two maps from \(C_2\times C_{2p}\). The index \(j\) runs through \(\F_p\).
\[
\begin{aligned}
 P_j=P'_j&=-(-1)^{[j=0]}\omega^{s_i j},\\
 T_j&=-(-1)^{[j=1]},&
 T'_j&=-(-1)^{[j=-1]} .
\end{aligned}
\]
These are the diagonal entries. All three matrices have determinant one.

For \(a\) even the matrices of \(T^aP^b\) agree. For \(a\) odd discard the common sign \((-1)^{a+b}\). When \(b\) is even, the singleton \(\{1\}\) of negative signs moves to \(\{-1\}\) by translation by \(-2\). When \(b\) is odd, \(\{0,1\}\) moves to \(\{-1,0\}\) by translation by \(-1\). A translation by \(d\) multiplies the exponential part by \(\omega^{s_i bd}\), giving the same power \(z^{bd}\) over all factors. Thus the maps are element-conjugate in the quotient.

There is no simultaneous conjugacy even after projection to one projective unitary factor. A scalar preserving the spectrum of \(P\) must have \(p\)-th power one, since the two signs of \(P^p\) have unequal multiplicities. The unique exceptional eigenspace of \(P^p\) then forces the scalar to be one, as \(P\) acts there by one. The two matrices for \(T\) disagree on the \(j=1\) eigenspace and agree on the \(j=0\) eigenspace. No common scalar relates them. Repeating blocks leaves this argument unchanged.

\subsection{A simultaneous central involution}

Use unit quaternions \(\Sp(1)=\SU(2)\), with \(i,j\) the standard quaternion units. In case \(-\) put \(\eta=\exp(2\pi i/2^{e+1})\). Each entry in the following display denotes a pair of lifts \((T,P)\).
\begin{equation}\label{quats}
\begin{array}{c|cc}
 &+&-\\ \hline
 D &(1,i)&(\eta,j)\\
 B &(i,1)&(i,1)\\
 C &(i,i)&(i,i)\\
 C'&(-i,i)&(-i,i)
\end{array}
\end{equation}
In case \(+\) the generators commute. In case \(-\) every block has
\(PTP^{-1}T^{-q}=-1\). In \(D\) this uses \(\eta^{q+1}=-1\), and in all other blocks it uses \(q\equiv3\pmod4\).

\begin{lemma}\label{diagonal}
Let each \(H_i\) be \(\SU(2m_i)\) or \(\Sp(m_i)\), with \(\sum_i m_i\ge3\). Suppose \(Z\subset\prod_i Z(H_i)\) is a finite \(2\)-group whose unique involution is the simultaneous minus sign. Then \((\prod_i H_i)/Z\) admits the required pair in both cases of Lemma~\ref{sources}.
\end{lemma}

\begin{proof}
Use at least one block of each of \(D,B,C\) in the total of \(\sum_i m_i\) positions, in any distribution among the factors. Use the standard two-dimensional complex realization of each quaternion block, also for a symplectic factor. For the second map change every \(C\) to \(C'\). The relations just checked, together with the powers of the generators, give homomorphisms to the quotient.

Only odd \(a\) need be considered. If \(b\) is even, each \(C\) value at \(T^aP^b\) is pure imaginary, so is conjugate to its negative in \(\Sp(1)\). If \(b\) is odd, the \(D\) and \(B\) values are pure imaginary. Multiply the second image by the simultaneous minus sign and conjugate those blocks.

Suppose one conjugator works in the quotient. Lifting it factor by factor exhibits an equivalence between the two systems of matrices up to central scalars \(\lambda(T),\lambda(P)\in Z\). These scalars define a character into \(Z\), since the defining relations on the two sets of lifts have identical central errors. The abelian \(2\)-group \(Z\) is cyclic and projection to each factor is injective, as every nontrivial subgroup contains the involution.

We first show the scalars are signs. In case \(-\), the relation gives \(\lambda(T)^{q-1}=1\), hence \(\lambda(T)^2=1\). In any factor containing \(D\), its \(D\) blocks are precisely the irreducible two-dimensional summands for the pair of lifted generators. Indeed \(j\) exchanges the distinct eigenlines of \(\eta\), while \(B,C,C'\) split into lines. Twisting by scalars preserves irreducibility. Comparing the determinant of \(P\) on one matched irreducible summand gives \(\lambda(P)^2=1\) in that factor and hence in \(Z\).

In case \(+\), all generator eigenvalues are fourth roots of unity, so both scalars have order dividing four. Their squares give the same sign character \(\delta\) in every factor. Squaring the simultaneous eigencharacters of the two generators and taking the union over all factors gives precisely the three nontrivial sign characters, on both sides. Translation of this set by \(\delta\) preserves it only for \(\delta=1\).

Thus a common sign character \(\lambda\) applies to all blocks. It preserves the block types. In case \(+\) they are distinguished by the squared eigencharacters, and in case \(-\) the two split types are distinguished in the same way. The \(D\) block has nonzero trace on \(T\), so \(\lambda(T)=1\). The \(B\) block forces \(\lambda(P)=1\). The value on \(TP\) in \(C\) changes from \(-1\) to \(1\), forcing \(\lambda(TP)=-1\), a contradiction.
\end{proof}

\subsection{Three factors modulo even signs}
The other quotient that we need is
\[
 H=\Sp(1)^3/Z_0,\qquad
 Z_0=\{(s_1,s_2,s_3)\in\{\pm1\}^3:s_1s_2s_3=1\}.
\]
Yu's Example 2.3 gives a counterexample from a finite group with a larger generating set. Here use, in order,
\[
                   (i,\zeta),\qquad (1,\zeta),\qquad D,
                 \qquad \zeta=\exp(\pi i/4).
\]
For the second map negate \(T\) in the first block. The relation error in case \(-\) is \((-1,1,-1)\) for both maps. In case \(+\) both pairs commute. The indicated powers of \(T,P\) are trivial.

When \(a\) is odd at least one value is pure imaginary. For \(b\) odd take the third block. For \(b=0\) or \(2\bmod4\) take the first or second block, respectively. Move the sign change to that block using \(Z_0\) and conjugate. If a simultaneous conjugator existed, it would match the original three blocks to themselves with sign characters \(\chi_k\) satisfying \(\prod_k\chi_k(T)=-1\). In blocks two and three the trace on \(T\) is nonzero. In block one the traces on \(P\) and \(TP\) are both nonzero. These traces force every \(\chi_k(T)=1\).

\section{The remaining compact groups}\label{reductions}

\subsection{The two proper central quotients of \texorpdfstring{\(\SU(4)\)}{SU(4)}}
First consider \(\SU(4)/\{\pm1\}\simeq\SO(6)\). In case \(+\) we use the construction of Weidner \cite[Theorem 24]{Wei} as in \cite[Proposition 7.3]{M}. Take three real planes with rotations \(i^a,i^b,i^{a+b}\) at \(T^aP^b\). In case \(-\) take two copies of the plane where \(T\) is a quarter-turn and \(P\) is a reflection, and a third plane where \(T=1\) and \(P\) is a quarter-turn. The two reflections give total determinant one. The relation in case \(-\) follows from inversion of the quarter-turn.

Each element has a real eigenvalue. In the first case at least one of \(a,b,a+b\) is even, and in the second use the first plane for \(b\) odd and the last plane for \(b\) even. A reflection in a real eigenline commutes with the given element. Thus conjugation by a fixed orientation-reversing isometry yields an element-conjugate pair in \(\SO(6)\). The full common centralizer in \(\mathrm O(6)\) preserves orientation. In case \(+\) the three plane characters are distinct up to inversion and nonreal, so the centralizer is a product of circles. In case \(-\) the dihedral plane has scalar real commutant and occurs twice. Its multiplicity group acts with determinant the square of its own determinant, and the last plane contributes a circle. This proves nonconjugacy.

For \(\PSU(4)\simeq\PU(4)\simeq\PSO(6)\) use the quotient \(C_2\times C_4\) in all cases, with projective representatives
\[
 \begin{aligned}
          P=P'&=\diag(1,1,i,-i),\\
          T&=\diag(1,1,1,-1),& T'&=\diag(1,1,-1,1).
 \end{aligned}
\]
When \(a\) is odd, for even \(b\) exchange the last two entries. For odd \(b\) exchange the first and last pairs and multiply by a scalar, since the two lists are
\((1,1,i^b,i^b)\) and \((1,1,-i^b,-i^b)\). Any simultaneous conjugator would preserve the unique repeated eigenvalue of \(P\) and hence both simple eigenlines. The required change on \(T\) is then impossible. This also explains why it is useful to handle the adjoint quotient separately.

\subsection{Spin groups}

For \(\Spin(7)\) use the subgroup
\[
  \bigl(\Spin(4)\times\Spin(3)\bigr)/\langle(-1,-1)\rangle
     =\Sp(1)^3/\langle(-1,-1,-1)\rangle
\]
over \(\SO(4)\times\SO(3)\), and the pair of Lemma~\ref{diagonal} in the order \(D,B,C\). In the real vector representation the first two factors act by \(x\mapsto a x b^{-1}\) on \(\HH\) and the third acts by conjugation on the imaginary quaternions. On \(\HH\), \(T\) has no real eigenvalues. In case \(+\) it is right multiplication by \(-i\). In case \(-\) its rotation angles are, up to sign, \(\pi/2\pm 2\pi/2^{e+1}\). On the last three coordinates its square is the identity. The two maps therefore force every intertwiner to preserve the \(4+3\) splitting.

An orientation-reversing isometry of \(\HH\) interchanges the two projective factors, up to inner conjugacy, as seen by composing with quaternion conjugation. Their \(P\) projections are nontrivial and trivial, respectively. Such an interchange is impossible. Hence the intertwiner preserves both orientations, and its spin lift lies in the displayed subgroup. Lemma~\ref{diagonal} rules it out.

The same maps remain nonconjugate in \(\Spin(8)\) under the inclusion fixing a unit vector \(v\). A conjugator would take \(v\) to another unit vector fixed by the second image. If the fixed space has dimension at least two, a rotation of that space, extended by the identity, can return the vector to \(v\). Lifting a path of such rotations from the identity centralizes the second spin image, since all commutators lie in the discrete covering kernel. If the fixed space is a line, a central lift of \(-I_8\) corrects the sign when necessary. We would have a conjugator in \(\Spin(7)\).

\subsection{Simple factors and their central products}

We spell out the reductions to keep control of the source. We use the standard compact root data and the Levi subgroups in \cite[Proposition 2.2]{Y}. In a simply connected semisimple group, the derived group of a torus centralizer is simply connected, as its simple coroots are part of a basis of the cocharacter lattice.

The simple groups of type \(A\) are covered by the odd central construction, Lemma~\ref{diagonal} with one factor, and the two quotients of \(\SU(4)\). The quotient of \(\SU(2)\) is acceptable. The groups \(\PSp(m)\) for \(m\ge3\) are covered by the same lemma, and \(\PSp(2)\simeq\SO(5)\). For all larger orthogonal and spin groups apply Lemma~\ref{levi}, as follows.
\begin{itemize}
\item In \(\SO(2n)\) or \(\PSO(2n)\), \(n\ge4\), use a maximal torus on a complement of dimension \(2n-6\). The derived factor on the remaining coordinates is \(\SO(6)\), which injects also in the adjoint quotient because the complement is nonzero.
\item In \(\Spin(n)\), \(n\ge9\), leave seven coordinates for odd \(n\) and eight for even \(n\). The same construction gives \(\Spin(7)\) or \(\Spin(8)\). In a half-spin quotient in dimension \(4n\ge12\) the subgroup \(\Spin(8)\) still injects, since the extra central element killed in the quotient acts as \(-I\) on the nonzero complement. Triality identifies the half-spin quotients in dimension eight with \(\SO(8)\).
\item In \(F_4\) take the Levi subsystem \(B_3\), giving \(\Spin(7)\). For each form of \(E_6,E_7,E_8\) take a Levi subsystem \(D_4\). Its derived group is a central quotient of \(\Spin(8)\), so triality and the cases just treated exhaust the possibilities.
\end{itemize}

Now present a compact connected semisimple group as
\[
                 K_0=(H_1\times\cdots\times H_s)/Z,
\]
where each \(H_i\) is simple and \(Z\) is central with trivial intersection with each individual factor. Such a presentation results from first dividing each simply connected factor by its own kernel. A pair in one \(H_i\) remains a pair in \(K_0\). Among the simple factors still to consider, those with nontrivial center are \(\SU(n)\) and \(\Sp(m)\), including \(\Sp(1)=\SU(2)\). An odd prime dividing \(|Z|\) is handled by the construction of Section~\ref{blocks}. Thus assume \(Z\) is a \(2\)-group.

Take a minimal nonempty support \(I\) of an involution in \(Z\). The subgroup supported on \(I\) in \(Z\) has just one involution, since in each coordinate the only possible nontrivial involution is \(-I\). Each factor in its support has the form \(\SU(2m_i)\) or \(\Sp(m_i)\). If \(\sum_{i\in I}m_i\ge3\), Lemma~\ref{diagonal} applies to this subproduct.

Otherwise all minimal supports are pairs of \(\Sp(1)\) factors. An element of order four would square to an involution supported entirely on factors with center of order divisible by four, which would contain a different minimal support. Thus \(Z\) is elementary abelian. Each support is a disjoint union of minimal supports, by successively subtracting an involution supported inside it. Two overlapping pairs generate the even signs on three factors, and the supported subgroup there is precisely the even signs since singletons are excluded. This is the three-factor construction of Section~\ref{blocks}. If all pairs are disjoint, their quotients are copies of \(\SO(4)\), leaving exactly the products on the list \eqref{list}. This is the support argument of \cite[Lemmas 2.5--2.6]{Y}.

\begin{proof}[Proof of Theorem~\ref{local}]
The preceding constructions give the stated pair whenever \(K_{\der}\) lies outside \eqref{list}. If \(f_1,f_2\) are the resulting maps, put
\[
              \varphi_i(w,x)=(f_i(w),w)
          \qquad (w\in\WF,\ x\in\SL_2(\C)).
\]
These parameters are bounded, hence generic by \cite[Section 2.2]{M}. They are inequivalent. For each \(r\), the representations after composition agree up to isomorphism, by equality of characters for finite images on the dual side and the common Weil factor in the split \(L\)-group. Equivalently one can apply \cite[Proposition 7.2]{M} directly. This gives all equalities \eqref{factors}. The converse follows from \cite[Theorem 1.1]{Y} and \cite[Theorems 4.2, 5.3 and 6.3]{M}.
\end{proof}

\section{Finite sources of order prime to \texorpdfstring{\(\lvert W\rvert\)}{the Weyl group order}}\label{reduction}

For Theorem~\ref{prime}, let \(S\) be a maximal torus of \(K\), with cocharacter lattice \(\Lambda\). We write it additively as
\(S=(\Lambda\otimes\R)/\Lambda\), so \(S[m]=\Lambda/m\Lambda\) under the map induced by division by \(m\).

We recall Wolf's torality theorem \cite[Corollary 1]{Wolf} and give the finite group argument for convenience. For its use on the arithmetic tensor curve see also \cite{XXIII}.

\begin{lemma}\label{toral}
A finite subgroup \(J\subset K\) with \(\gcd(|J|,|W|)=1\) is contained in a torus. For maps with image in \(S\), conjugacy in \(K\) is equivalent to simultaneous conjugacy by \(W\).
\end{lemma}

\begin{proof}
For any subgroup \(B\subset S\), \(S\) is a maximal torus of \(Z_K(B)^\circ\). Every component of \(Z_K(B)\) meets the normalizer of \(S\), by conjugacy of maximal tori in this identity component. Its group of components therefore has order dividing \(|W|\), and the Weyl group of its identity component embeds in \(W\). Likewise, if conjugation carries a subgroup of \(S\) into \(S\), the conjugator can be adjusted by the connected centralizer of the image to normalize \(S\). This proves the last assertion.

First let \(J\) be a \(p\)-group. Induct on \((\dim K,|J|)\) in lexicographic order. If \(J\) meets \(Z(K)\) nontrivially, apply induction in \(K/Z(K)\), whose Weyl group is unchanged. The inverse image of a maximal torus is a maximal torus since \(Z(K)\subset S\). Otherwise choose \(1\ne z\in Z(J)\), after discarding the trivial case. Put \(z\) in \(S\). Then \(J\subset Z_K(z)^\circ\) by the component bound, and this connected centralizer has smaller dimension.

For a general \(J\), let \(D\) be a Sylow subgroup. It is toral, hence abelian. Its normalizer in \(J\) acts on it through a subquotient of \(W\) by the first paragraph, so acts trivially. Burnside's normal complement argument now makes \(J\) abelian. To see this directly, two elements of \(D\) conjugate in \(J\) coincide. Indeed, if \(x d x^{-1}\in D\), the Sylow subgroups \(D,xDx^{-1}\) of \(Z_J(x d x^{-1})\) are conjugate in that centralizer, reducing to the normalizer. Transfer \(J\to D\) thus restricts to \(d\mapsto d^{[J:D]}\) on \(D\). In the coset formula for transfer, an orbit of length \(a\) contributes a conjugate in \(D\) of \(d^a\), hence \(d^a\). This power map on \(D\) is invertible. The product of the transfers for all primes surjects onto the product of the chosen Sylow subgroups, since their orders are pairwise coprime. The orders agree, so \(J\) is abelian.

Finally put one Sylow subgroup \(D\) in a torus. Then \(J\subset Z_K(D)^\circ\). The product of the other Sylow subgroups is toral there by induction on the number of primes. A maximal torus containing this product also contains \(D\), which is central there.
\end{proof}

\subsection{Pointwise stabilizers}

For any finite subset of \(S\) of orders prime to \(|W|\), its pointwise stabilizer \(H\) in \(W\) is parabolic. Indeed use a common denominator \(m\) prime to \(|W|\). Lift each residue vector \(x\in\Lambda/m\Lambda\) to \(\tilde x\in\Lambda\), then replace the lift by
\[
              c\sum_{h\in H}h\tilde x,
              \qquad c|H|\equiv1\pmod m.
\]
The new lifts are fixed by \(H\), and any Weyl element fixing them fixes all the original residues. Their pointwise stabilizer is the stabilizer of a generic real linear combination, hence parabolic. In particular for a single point \(x\) it is generated by reflections in the roots vanishing at \(x\) modulo \(m\) when \(m\) is prime to \(|W|\). Indeed a root reflection acts by subtracting its root value times the coroot. The coroot is primitive at these primes since its pairing with the root is two. The assertion is vacuous when there are no roots.

For \(p\nmid|W|\) and any parabolic subgroup \(H\), the representation on \(\Lambda/p\Lambda\) is the sum of a fixed space and the usual coroot representations of the components of \(H\). After conjugating to a standard parabolic, the Cartan matrix on its simple roots is invertible modulo \(p\), since its determinant has prime factors dividing \(|H|\). Thus the simple coroots span a direct complement to the common kernel of those roots. We use these facts also inside a parabolic group. Parabolics are transitive, and a component of type \(F_4\) or \(E_8\) in a parabolic must already be a component of \(W\).

\subsection{Passage to elementary abelian sources}

Suppose that two maps on \(\Gamma\) are element-conjugate. They have the same kernel, and by Lemma~\ref{toral} we may compare two maps on a finite abelian group \(M\) with values in \(S\), up to the action of \(W\). We give a reduction suitable even for arbitrary exponents.

\begin{lemma}\label{induction}
Let \(M\) be finite abelian of order prime to \(|W|\). For each prime \(p\) with noncyclic primary part in \(M\), suppose that for every parabolic \(H\subset W\) the following assertion holds. Two linear maps from any \(\F_p\)-space into \(S[p]\) with values in the same \(H\)-orbit at every input differ by a single \(h\in H\). Then the analogous assertion holds for maps \(M\to S\) and for all these \(H\).
\end{lemma}

\begin{proof}
Induct on the order of \(M\), allowing all parabolics at once. We write \(W\) for the current acting group and \(f,g\) for the maps. For a cyclic group match one generator. For an elementary abelian group the hypothesis applies.

Suppose \(M=B\oplus D\) with nontrivial factors of coprime orders. By induction arrange \(f=g\) on \(B\). Fix \(x\in D\), and choose \(w\in W\) with \(wf(x)=g(x)\). At each \(x+b\), \(b\in B\), a conjugator must match the two terms separately by coprimality. Thus \(f|_B\) and \(w^{-1}g|_B\) are pointwise equivalent under \(W_{f(x)}\). By induction they are simultaneously equivalent under that group. Composing with \(w\) gives an element fixing \(f(B)\) pointwise and carrying \(f(x)\) to \(g(x)\). Now apply induction on \(D\) under the pointwise stabilizer of \(f(B)\).

It remains to treat a noncyclic \(p\)-group of exponent at least \(p^2\). First align the two maps on the proper subgroup
\[
                            pM+M[p].
\]
It is proper by projection to a cyclic summand of maximal order. For \(x\in M\), set \(J=W_{f(px)}\). Every element matching the values at \(x+b\) for \(b\in M[p]\) belongs to \(J\). In the \(p\)-primary torsion of \(S\) there is a \(J\)-fixed \(t\) with \(pt=f(px)\). Take any preimage there and average over \(J\), using invertibility of \(|J|\) on this torsion group.

Consider the linear maps on \(\F_p\oplus M[p]\) given by
\[
        (a,b)\longmapsto a(f(x)-t)+f(b),\qquad
        (a,b)\longmapsto a(g(x)-t)+g(b).
\]
Both take values in \(S[p]\). For \(a=1\) their values match under \(J\), hence also for every \(a\ne0\) by scaling. For \(a=0\) the values agree. By hypothesis one \(j\in J\) matches these maps. It fixes \(f(M[p])\) pointwise and takes \(f(x)\) to \(g(x)\).

Write \(H\) for the pointwise stabilizer of \(f(M[p])\). We have just proved pointwise equivalence under \(H\) on all of \(M\). The averaging projection onto the \(H\)-fixed part of the \(p\)-primary torsion takes \(f\) and \(g\) to the same map \(f_0\). Subtract \(f_0\) from both. The resulting maps kill \(M[p]\), remain pointwise equivalent under \(H\), and agree up to one element of \(H\) by induction on \(M/M[p]\). Adding back \(f_0\) proves the assertion.
\end{proof}

\section{Matching weights and their restrictions}\label{slices}

Let \(V\) be a coroot representation over \(\F_p\), with \(p\nmid |W|\). Suppose
\(f,g\colon M\to V\) are linear maps from a finite-dimensional \(\F_p\)-space and are pointwise equivalent under \(W\). Fixed summands already agree. Different components of the root system can be handled independently since the Weyl group is a direct product.

\subsection{Polynomial identities from finite sets}

There is a distinction between matching values of invariant polynomials on \(M\) and matching their pullbacks in \(\F_p[M]\), the polynomial ring. For example \(X^pY-XY^p\) vanishes at every rational point. We will need identities in the polynomial ring for invariants of degree as high as \(30\).

\begin{lemma}\label{weights}
For any finite \(W\)-stable multiset \(O\) of linear forms on \(V\) we have equality of multisets on \(M\)
\begin{equation}\label{match}
              \{\lambda f:\lambda\in O\}=\{\lambda g:\lambda\in O\}.
\end{equation}
If \(f(a)=g(a)=x\), the same assertion holds separately for every slice
\(O_{x,b}=\{\lambda\in O:\lambda(x)=b\}\), \(b\in\F_p\).
\end{lemma}

\begin{proof}
Use a primitive complex \(p\)-th root of unity \(\xi\). The two functions
\[
        u\longmapsto\sum_{\lambda\in O}\xi^{\lambda(f(u))},
        \qquad
        u\longmapsto\sum_{\lambda\in O}\xi^{\lambda(g(u))}
\]
agree by pointwise equivalence. Orthogonality of the complex characters of the additive group \(M\) recovers the multiplicity of each form. Evaluation of a matched form at \(a\) gives the slice assertion.
\end{proof}

Thus every power sum \(\sum_{\lambda\in O}\lambda^d\) has identical polynomial pullbacks, as does every slice power sum after a common value is fixed. If the pullbacks of generators for the invariants of \(W\), or even of a subgroup \(H\subset W\), agree, there is one conjugator in that group. Indeed over \(\overline{\F}_p\) invariants separate finite orbits, by interpolation and averaging. The extended space is a union of the finitely many linear subspaces \(\ker(g-hf)\), \(h\in H\). Over the infinite field one of these kernels must be the whole space.

For \(A_{r}\) take the coordinate forms on the sum-zero subspace of \(\F_p^{r+1}\). Equation~\eqref{match} gives a permutation. For \(B_r,C_r,D_r\) take the multiset of the \(r\) coordinates and their negatives. This gives a signed permutation, by matching multiplicities modulo sign, including any zero forms. In type \(D_r\) we must arrange an even number of sign changes. If some coordinate vanishes identically its sign is free. Otherwise the product of the coordinate forms is a nonzero polynomial on \(M\). Its values agree for the two maps since the product is \(W(D_r)\)-invariant. Here \(r<p\) since \(r!\mid |W(D_r)|\). Equality of values implies polynomial equality by interpolation in each variable, so the signed permutation is even.

\subsection{A criterion using gradients}

We recall the invariant theory used in the exceptional cases. For a parabolic \(H\) acting on \(V\) of dimension \(r\), its invariants form a polynomial algebra, by the nonmodular reflection theorem \cite{CST}. The fundamental degrees are the ordinary ones, including a degree one for each fixed coordinate. Indeed the averaging projection on each homogeneous piece over \(\Z_{(p)}\) is a direct summand, so the Hilbert series is unchanged by reduction. In characteristic zero the degrees \(d_i\) satisfy
\[
                 \prod_i d_i=|H|,\qquad
                 \sum_i(d_i-1)=N_H,
\]
where \(N_H\) counts the positive roots of \(H\). See \cite{Hum} for the degrees, the chamber description of parabolics and the affine alcove used below.

\begin{lemma}\label{gradient}
Let \(P_1,\ldots,P_r\) be homogeneous \(H\)-invariants of positive degrees \(e_i\) with \(\sum_i(e_i-1)=N_H\). If their gradients are independent at one point over an extension of \(\F_p\), then the \(P_i\) generate \(\F_p[V]^H\).
\end{lemma}

\begin{proof}
Write each \(P_i\) as a polynomial in homogeneous basic invariants \(Q_j\). The determinant of the matrix of derivatives with respect to the \(Q_j\) is nonzero by the chain rule. Its weighted degree is \(\sum e_i-\sum d_j=0\), so it is a nonzero constant. Evaluating in the polynomial algebra at \(Q=0\) gives an invertible linear coefficient matrix. This matrix respects degrees. Induction in the degree solves for each block of \(Q_j\), since every nonlinear term uses smaller positive degrees.
\end{proof}

\subsection{The first test in exceptional type}

The fundamental degrees are
\[
\begin{array}{c|l}
 G_2&2,6\\
 F_4&2,6,8,12\\
 E_6&2,5,6,8,9,12\\
 E_7&2,6,8,10,12,14,18\\
 E_8&2,8,12,14,18,20,24,30 .
\end{array}
\]
When the largest degree is less than \(p\), interpolation on \(M\) applies to all basic invariants. Equality with that degree is excluded by \(p\nmid |W|\).

For the remaining primes use the integral Cartan matrix \(L\) with rows the simple roots in fundamental weight coordinates. The nodes \(1,\ldots,r\) form a chain in \(G_2,F_4\), with \(L_{12}=-3\) in \(G_2\) and \(L_{23}=-2\) in \(F_4\). The reverse entries are \(-1\). In type \(E_r\) the chain is \(1,\ldots,r-1\) and node \(r\) attaches to node \(3\). For the indicated fundamental weight \(\omega_j\), form \(O=W\omega_j\) over the integers. Reduction modulo \(p\) retains multiplicities.

Take \(P_d=\sum_{\lambda\in O}\lambda^d\) for each basic degree \(d\). In characteristic zero the Jacobian is alternating, hence divisible by the product of the positive roots. Its degree is exactly the number of positive roots. To compute the constant, take \(y=\operatorname{adj}(L)\mathbf{1}\) in coroot coordinates. All simple root values are \(\det L>0\). The absolute constant is
\begin{equation}\label{constant}
  k=\frac{\big|\det\big(d\sum_{\lambda\in O}\lambda(y)^{d-1}
                       \lambda_i\big)_{d,i}\big|}
             {\prod_{\alpha>0}\alpha(y)}.
\end{equation}
The table lists primes below the largest degree, prime to the Weyl group order, that divide \(k\). We include the full constants in the accompanying calculation.
\[
\begin{array}{c|r|r|l}
       & j & |O| & \text{remaining primes}\\ \hline
 G_2&2&6&\varnothing\\
 F_4&4&24&5\\
 E_6&1&27&7\\
 E_7&1&126&11\\
 E_8&7&240&11,13,17,19
\end{array}
\]
For all other primes under consideration reduction gives a nonzero Jacobian polynomial, since every root remains a nonzero linear form. Lemmas~\ref{weights} and \ref{gradient} finish these cases. Here it is the constant in the polynomial identity, rather than the value of the Jacobian at \(y\) modulo \(p\), that is used. In small characteristic \(y\) itself can lie on a reflecting hyperplane.

\section{Four small primes and their stabilizers}\label{finite}

A single common value of the two maps can reduce the problem from \(W\) to a proper parabolic. We explain how to find such a value without enumerating pairs of maps. In this section we treat \((E_6,7),(E_7,11),(E_8,17),(E_8,19)\).

If \(f(M)\) has dimension at most one, the common kernel and one nonzero value suffice. Otherwise take any plane \(U\subset f(M)\). Write \(N\) for the number of positive roots of \(W\) and \(n_x\) for the number vanishing at \(x\). For a nonzero \(x\) this number depends only on its line. Denoting by \(n_U\) the number vanishing on the whole plane, we have
\begin{equation}\label{plane}
               \sum_{\ell\in\mathbf P(U)}n_\ell=N+p n_U.
\end{equation}
Indeed every other positive root vanishes on just one line of the plane. Choose \(0\ne x=f(a)\) with \((p+1)n_x\ge N\). By an initial conjugation arrange \(g(a)=x\) too.

For \(H=W_x\) we have \(N_H=n_x\). By Lemma~\ref{weights} we may now use the polynomials
\begin{equation}\label{slicepower}
        P_{O,b,d}=\sum_{\substack{\lambda\in O\\\lambda(x)=b}}\lambda^d,
       \qquad b\in\F_p,\qquad 1\le d\le18,\qquad p\nmid d.
\end{equation}
Each is \(H\)-invariant. The forms in one slice need not constitute a single \(H\)-orbit.

\begin{proposition}\label{finitecheck}
For the four cases above and every nonzero \(x\) with \((p+1)n_x\ge N\), the polynomials \eqref{slicepower} for the orbits specified below contain \(r\) with independent gradients and total degree \(r+n_x\).
\end{proposition}

\begin{proof}
Here are the complete finite calculation and its bounds. An exact implementation using only integer arithmetic is supplied as \texttt{verify.py}. We list the indices of the fundamental weights used, the number of nonzero orbits of \(x\), the number left by \eqref{plane}, and the largest degree selected in any of the tests.
\[
\begin{array}{c|r|c|r|r|r}
       &p&j&\text{nonzero}&\text{tested}&\max d\\ \hline
 E_6& 7&1,6&76&66&8\\
 E_7&11&1,6&351&295&12\\
 E_8&17&7&1172&1046&18\\
 E_8&19&7&1975&1794&18
\end{array}
\]
The orbit sizes for the additional weights are \(72\) in \(E_6\) and \(56\) in \(E_7\).

To reproduce the enumeration, generate each orbit by closing a row \(v\) under \(v\mapsto v-v_i L_{i,*}\) at every node. The roots in these simply laced systems form the orbit of the first row of \(L\). Multiplication on the right by \(L^{-1}\) gives simple-root coordinates. Take their componentwise maxima to obtain the coefficients \(c_i\) of the highest root, checking that this vector occurs. Loop through
\[
 m\in\Z_{\ge0}^r,\qquad \sum_i c_i m_i\le p,\qquad
                   L^{-1}m\in\Z^r.
\]
Use \(x=L^{-1}m\bmod p\), discarding zero. These are representatives because \(x/p\) in the real coroot space is taken modulo the coroot lattice and the Weyl group. The closed fundamental alcove for the affine Weyl group is precisely the region just used, with the coordinates divided by \(p\).

For clarity we specify the points of evaluation. Put \(u=\operatorname{adj}(L)\mathbf1\), and let \(z^2=b_0\) over \(\F_p\), with \(b_0\) a nonsquare. Evaluate at \(u+zw\) with
\[
\begin{array}{c|r|r|l}
        &p & b_0 & w\\ \hline
 E_6& 7&3&(0,0,0,1,2,0)\\
 E_7&11&2&(0,0,0,0,1,0,1)\\
 E_8&17&3&(0,0,0,0,0,1,2,1)\\
 E_8&19&2&(0,0,0,1,0,1,0,0)
\end{array}
\]
For each \(x\) compute \(n_x\) by counting the roots evaluating to zero and dividing by two. Skip \(x\) if \((p+1)n_x<N\). For the remaining \(x\) initialize a row space \(B=0\) over \(\F_p\) and a counter \(s=0\). In increasing degree \(d\) in \eqref{slicepower}, put \(k=\dim B\) before processing the degree. For each orbit and slice form
\[
              A+zD=\sum_{\lambda(x)=b,\ \lambda\in O}
                           \lambda(u+zw)^{d-1}\lambda .
\]
Insert both \((A,D)\) and \((b_0 D,A)\) into \(B\). These are the gradient divided by \(d\) and its multiple by \(z\), in two-coordinate notation. After this degree add \((d-1)(\dim B-k)/2\) to \(s\), and stop if \(\dim B=2r\). In each of the \(3201\) tests the final dimension is \(2r\) and \(s=n_x\). The rank increases counted over \(\F_{p^2}\) thus select the required gradients.
\end{proof}

Lemma~\ref{gradient} now gives generators for the entire invariant ring of \(W_x\), and the argument following Lemma~\ref{weights} gives simultaneous conjugacy under \(W_x\). The choice of a plane in \eqref{plane} did not restrict the dimension of the source.

\section{Three planes with extra symmetries}\label{planes}

Use standard Euclidean coordinates in dimensions \(n=4,8\). The root systems are realized by the roots \(\pm e_i\pm e_j\), together with all half-sign vectors in \(F_4\) and the half-sign vectors with an even number of minus signs in \(E_8\). In \(F_4\) include also the coordinate roots \(\pm e_i\). At our odd primes the coroot lattice gives all of \(\F_p^n\), since it contains the even-sum lattice and has denominators at most two.

For each row below map the two generators of \(\F_p^2\) to \(u,v\). The second map takes them to \(u,v+u\) for \(p=5,11\), and to \(u,-v\) for \(p=13\).
\[
\begin{array}{c|l|l}
p &u&v\\ \hline
5 &(1,0,0,-2)&(0,1,2,0)\\
11&(1,0,1,-3,1,2,5,5)&(0,1,3,1,-2,1,-5,5)\\
13&(0,0,0,0,1,2,3,5)&(1,2,3,5,-3,-5,1,2)
\end{array}
\]
Each pair is linearly independent. A single Weyl element matching the maps at \(5\) or \(11\) would restrict on the plane to a nontrivial transvection of order \(p\), impossible since \(p\nmid |W|\).

At \(13\), the only roots vanishing at \(u\) are the \(D_4\) roots on the first four coordinates. Indeed the last four entries are nonzero and distinct up to sign, and every signed sum of them is odd and of absolute value at most \(11\). By the stabilizer argument in Section~\ref{reduction}, \(W_u\) fixes each of the last four coordinates. It cannot send \(v\) to \(-v\).

\subsection{Elementwise verification}

Put \(z(t)=v+tu\). The following table gives words in half-root reflections, applied from left to right. A string \(h\) of signs denotes the operation
\[
                     x\longmapsto x-\frac{2(x,h)}{n}h .
\]
A dot denotes the empty word. After the word, apply an even signed permutation. The targets are \(z(t+1)\) for \(5,11\) and \(z(-t)\) for \(13\).
\[
\begin{array}{r|l|l|l}
 t&5&11&13\\ \hline
 0&\texttt{++++}&\texttt{+---+-++}&\cdot\\
 1&\texttt{++++ +++-}&\texttt{++-+--+-}&\cdot\\
 2&\cdot&\texttt{+-++---+}&\texttt{+++---+-}\\
 3&\texttt{+++- ++++}&\texttt{++++++++}&\texttt{++----++}\\
 4&\texttt{++++}&\texttt{+++--+++}&\texttt{++------}\\
 5&&\texttt{+++++--+}&\cdot\\
 6&&\texttt{+++-+++-}&\texttt{++++++++ +--+-++-}\\
 7&&\texttt{++-+++-+}&\\
 8&&\texttt{++-+++-+}&\\
 9&&\texttt{++-++++-}&\\
10&&\texttt{+++-+-++}&
\end{array}
\]
The check at each entry consists of reducing the coordinates to the interval \([-(p-1)/2,(p-1)/2]\) and comparing the multisets of absolute values and the products of the coordinates with those of the target. The products detect the parity of the required sign changes when all entries are nonzero. A zero entry allows either parity. For instance at \(5\), \(z(0)=(0,1,2,0)\) is sent by the first reflection to \((1,2,-2,1)\) modulo five, which differs from \(z(1)=(1,1,2,-2)\) by a permutation. The same two tests are included in \texttt{verify.py} for the entire table.

At \(13\) the omitted values follow by reversing the conjugacy for \(-t\). Apply also the global minus sign in \(W(D_8)\), giving \(-v+tu\). Multiples of \(u\) already agree. Scaling now proves element-conjugacy on each entire plane.

\begin{proof}[Proof of Theorem~\ref{prime}]
By Lemma~\ref{toral} we reduce to torus-valued maps on the abelianization. If the required quotient does not exist, the primary part of \(\abg\) at each prime in \(\mathcal E(K)\) is cyclic. For each noncyclic primary part and each parabolic the elementary assertion of Lemma~\ref{induction} holds by Sections~\ref{slices} and \ref{finite}. Indeed the only excluded components and primes are those treated in this section. The lemma proves simultaneous conjugacy. Conversely the displayed planes yield counterexamples by inflation from the indicated quotients. In the direct sum of coroot representations put all other coordinates equal to zero. The toral conjugacy criterion and the compact-to-complex argument of Section~\ref{quotients} finish the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{field}]
Two element-conjugate maps have the same kernel. Apply the theorem to their common finite quotient. Local reciprocity identifies the finite abelian quotients with those of \(F^\times\). Besides the uniformizer, a second direction of order \(p\) is available exactly when the units have a quotient of that order. The residue units are cyclic of order \(q-1\), and the principal units form a pro-group for the residue characteristic with a nonzero first graded piece. This proves the condition. In the converse direction the two maps constructed above have the same image plane.
\end{proof}

\section{Finite tests for a fixed parameter}\label{tests}

Corollary~\ref{field} admits two improvements. The order condition need only concern the components of a Zariski closure, so the parameter can have infinite image. Also, to recognize a specified generic parameter it suffices in the positive cases to check a finite list of orders at \(s=0\). The twists on this list depend on the parameter to be recognized.

Write \(f\colon\WF\to\bG\) for the semisimple Weil part of the Weil--Deligne pair attached to a parameter \(\varphi\), using \cite[(2.2)]{M}. When the Deligne part is nontrivial, \(f\) includes its diagonal correction. Choose a finite set \(\mathcal R\) of irreducible algebraic representations of \(\bG\) whose characters generate the algebra of regular class functions. Such a set exists by the description as Weyl invariants of a Laurent polynomial ring and the character basis. View \(r\in\mathcal R\) as trivial on the Weil factor of the split \(L\)-group. For each distinct irreducible constituent \(X\) of \(r\circ f\), put
\[
     d_\varphi(r,X)=\operatorname{ord}_{s=0}
               \gamma(s,(r\circ\varphi)\otimes X^\vee,\psi),
\]
with zeros counted positively and \(X^\vee\) given trivial Deligne part. We use the same expression for a second parameter, whether or not \(X\) occurs in it.

\begin{theorem}\label{orders}
Fix a generic \(\varphi\), and put \(B=\overline{f(\WF)}^{\,\mathrm{Zar}}\), \(Q=B/B^\circ\), \(L=Z_{\bG}(B^\circ)\). Suppose either
\begin{enumerate}
\item \(\bG\) is acceptable, or
\item \(\gcd(|Q|,|W|)=1\) and \(Q\) has no quotient \(C_p^2\) with \(p\in\mathcal E(L)\), using the root system of \(L\).
\end{enumerate}
A generic parameter \(\varphi'\) is equivalent to \(\varphi\) if and only if
\begin{equation}\label{onesided}
       d_{\varphi'}(r,X)\ge d_\varphi(r,X)
       \quad(r\in\mathcal R,\ X\text{ occurring in }r\circ f).
\end{equation}
There are at most \(\sum_{r\in\mathcal R}\dim r\) tests. In case \(2\) all twists are characters, and there is no order hypothesis on \(\varphi'\).
\end{theorem}

\begin{proof}
We first recover \(r\circ f\). Use geometric Frobenius for local factors and write \(\nu\) for the unramified character taking it to \(q^{-1}\). For \(V=r\circ f\) let \(m_V(X)\) denote multiplicity. By \cite[(2.3)]{M} the gamma factor is unchanged on passing to the semisimple Weil part. The usual quotient of \(L\)-factors gives
\begin{equation}\label{difference}
                  d_\varphi(r,X)=m_V(X)-m_V(X\otimes\nu).
\end{equation}
Indeed the epsilon factor is a unit at zero. The denominator \(L(s,V\otimes X^\vee)\) has pole order the multiplicity of eigenvalue one of geometric Frobenius on the inertia invariants. The numerator \(L(1-s,V^\vee\otimes X)\) has pole order the multiplicity of \(q^{-1}\) on the original inertia invariants. These multiplicities give the two terms in \eqref{difference} by Schur's lemma. The representations here are semisimple, as inertia is finite and a power of Frobenius acts centrally and semisimply.

Fix \(X\) occurring in \(V\) and take \(j\ge1\) minimal with \(X\otimes\nu^j\) absent. This exists since the twists are distinct by their determinants. Sum \eqref{onesided} along \(X,\ldots,X\otimes\nu^{j-1}\). For \(V'=r\circ f'\) the result is
\[
         m_{V'}(X)\ \ge\ m_V(X)+m_{V'}(X\otimes\nu^j)
                        \ \ge\ m_V(X).
\]
The dimensions are equal. Thus \(V'\simeq V\) for each \(r\in\mathcal R\). The characters separate semisimple conjugacy classes, so \(f\) and \(f'\) are element-conjugate. In case \(1\) use \cite[Theorem 5.3]{M}.

For case \(2\), the connected group \(B^\circ\) is a central torus in \(B\). Indeed a power of a Frobenius lift centralizes the finite inertia image, and the cyclic subgroup generated by this power is central of finite index in \(f(\WF)\). Its generator is semisimple. Thus \(L\) is connected reductive with Weyl group parabolic in \(W\). The group \(Q\) lies in \(L/B^\circ\), so by Lemma~\ref{toral} and compact conjugation it lies in a torus there. It follows that \(B\) is toral, in particular all \(X\) used in \eqref{onesided} are characters.

To compare with \(f'\), embed \(\bG\) faithfully in a general linear group. The two representations have identical characters and are semisimple, so conjugation by a matrix identifies their Zariski closures and matches \(f(w)\) with \(f'(w)\). Consequently the second closure is also toral in \(\bG\) by the preceding argument, with the same order of its component group. Conjugate the two closures into a common maximal torus and let \(\beta\) denote the resulting isomorphism from the first to the second.

The finitely many closed conditions \(\beta(b)=w b\), \(w\in W\), cover a dense subset of \(B\), hence all of \(B\). On each component one condition holds identically, by irreducibility. First adjust by a Weyl element so that \(\beta\) is the identity on \(B^\circ\). Every condition holding identically on a coset now has \(w\) fixing \(B^\circ\) pointwise, by taking ratios. Thus its \(w\) belongs to the Weyl group of \(L\). Choose a finite complement to \(B^\circ\) in \(B\) by lifting cyclic generators of \(Q\) and correcting their powers in the divisible torus. On this complement Theorem~\ref{prime} gives a single conjugator in \(L\). It works on the connected torus as well. We have proved conjugacy of the semisimple Weil parts in both cases. Genericity gives equivalence of the parameters by \cite[Lemma 2.1]{M}. The necessity of \eqref{onesided} is immediate.
\end{proof}

\begin{corollary}\label{sharpweils}
For fixed \(F\) and \(\bG\), the order tests \eqref{onesided} recognize every generic parameter with \(|\pi_0(B)|\) prime to \(|W|\), among all generic parameters, exactly when there is no prime satisfying the three conditions of Corollary~\ref{field}.
\end{corollary}

\begin{proof}
The finite component group \(Q\) is a continuous quotient of \(\WF\) and \(\mathcal E(L)\subset\mathcal E(K)\). Local reciprocity gives the sufficiency by Theorem~\ref{orders}. When such a prime exists, the plane examples of Corollary~\ref{field} give bounded parameters with all factors \eqref{factors} equal.
\end{proof}

\section{The Chern subring at odd primes}\label{oddproof}

Green and Leary \cite[Proposition 7.1 and Corollary 7.3]{GL} compare the Quillen category with the category of injections between elementary abelian \(p\)-subgroups preserving every element's conjugacy class. Equality is equivalent to the \(F\)-isomorphism of Theorem~\ref{odd}, or to a homeomorphism on the associated varieties over an algebraically closed field of characteristic \(p\). Equivalently, element-conjugate maps from every elementary abelian \(p\)-group must be conjugate. Indeed, the maps have a common kernel, and after dividing by it we may take one map to be an inclusion.

We will show that condition \(3\) implies condition \(2\) and exhibit elementary abelian witnesses whenever condition \(3\) fails. We use the order of the Weyl group only where its prime divisors permit the application of Theorem~\ref{prime}.

\subsection{Central covers and products}

Let \(P\) be a finite \(p\)-group. A central isogeny with kernel of order prime to \(p\) preserves the conjugacy problem for \(P\) in both directions. Every map from \(P\) has a unique lift through this isogeny. To see this, take a Sylow \(p\)-subgroup in the pullback extension, which maps isomorphically to \(P\). Two lifts differ by a character into the central kernel, necessarily trivial. The same argument on each cyclic subgroup shows that the lifts are element-conjugate whenever the original maps are, and lifting a conjugator proves the simultaneous assertion.

To prove a positive assertion for all \(p\)-groups, it suffices to prove it for \(D=K_{\der}\). For two element-conjugate maps into \(K\), their compositions with \(K\to K/D\) are identical. Pull back the isogeny \(Z(K)^\circ\to K/D\) along this common map, and take a Sylow \(p\)-subgroup \(P'\) of the pullback. It surjects onto \(P\). On \(P'\) we can divide both maps by the same central lift and obtain element-conjugate maps to \(D\). Any conjugator for these maps works on \(P\). For negative assertions an example in \(D\) already works in \(K\).

If \(p\nmid|\Delta|\), the first observation therefore reduces the positive direction to simply connected simple factors. Conversely, a negative example in an embedded simple factor survives in \(D\), by the observation following Lemma~\ref{levi}. This works for each isogeny type of the embedded factor.

Suppose \(p\mid|\Delta|\). The possible simple factors supporting an element \(z\in\Delta\) of order \(p\) are special unitary groups and simply connected \(E_6\) at \(3\). The \(E_6\) case will be handled for both isogeny types below, so we may assume all factors on the support are special unitary. Here the projective construction in \cite[Examples 2.6--2.7]{Y} applies with repeated blocks. Put \(z_i=\omega^{s_i}I\) as before. On each \(p\)-dimensional block let \(A e_j=\omega^j e_j\), \(B e_j=e_{j+1}\), \(j\in\F_p\). Use the pairs of generators
\[
                         (A,B^{s_i}),\qquad (A,B^{-s_i}).
\]
Taking all supported blocks, with identity elsewhere, the commutators are \(z\) and \(z^{-1}\), so the images define maps on \(C_p^2\). Every nonidentity input gives all \(p\)-th roots of unity as eigenvalues once on each block. For a nonzero shift this follows from the cycle of length \(p\) and the product of its coefficients being one. For zero shift it follows from the diagonal entries. Thus the maps are element-conjugate. A simultaneous conjugacy would preserve the commutator of lifts, since changes of lifts are central. This contradicts \(z\ne z^{-1}\).

\subsection{The dimension threshold in type \texorpdfstring{\(D_n\)}{D}}

The groups \(\SU(n),\Sp(n),\SO(2n+1),G_2\) are acceptable by \cite[Theorem 1.1]{Y}. In type \(B\) use also the double cover, since \(p\) is odd. In type \(D_n\) every central isogeny from the simply connected group has kernel a \(2\)-group. Work in \(\SO(2n)\).

An element-conjugate pair gives isomorphic orthogonal representations, by equality of characters and polar decomposition. If simultaneous conjugacy fails in \(\SO(2n)\), a common intertwiner in \(\mathrm O(2n)\) must reverse orientation. The representation has no nonzero fixed vector, since reflection in its line would correct the orientation. Yet every element has a fixed vector. In fact its orthogonal centralizer contains an orientation-reversing element by comparison with an individual special orthogonal intertwiner. If it had no real eigenvalue this centralizer would be a product of unitary groups. The only possible real eigenvalue is one, since \(p\) is odd.

A nontrivial irreducible complex representation of a finite group of odd order is not self-dual. Its Frobenius--Schur indicator vanishes because squaring permutes the group. Decompose our real representation into underlying real spaces of irreducible complex representations of total complex dimension \(n\). Each complex degree is a power of \(p\). If \(n\le p\) and a nonlinear irreducible occurs, it is the whole complex list. The image is a nontrivial finite \(p\)-group. A nonidentity central element of that image acts by a scalar different from one. This contradicts the fixed-vector condition.

If all the representations are linear, their kernels must cover \(P\). Each lies in a maximal subgroup of index \(p\). Even \(p\) such subgroups cannot cover \(P\), since they all contain the identity and the sum of their sizes is only \(|P|\). This proves the positive assertion for \(n\le p\).

For \(n\ge p+1\), take all \(p+1\) lines in the dual of \(\F_p^2\) and one nonzero form on each line. Use the corresponding complex characters as rotations on real planes, repeating a character if necessary. Every element fixes a plane. There is no trivial constituent and the common orthogonal centralizer is a product of unitary groups. Reversing one orientation gives the required pair, just as in Section~\ref{reductions}. The four-plane example of \cite[Example 6.9]{X} is the case \(p=3,n=4\).

One can see the obstruction directly in cohomology. Restrict the Euler class \(e\) of the standard oriented real representation along these two maps, using their unique lifts for \(\Spin(2n)\). In \(H^*(BC_p^2;\F_p)\) these restrictions are opposite nonzero products of linear forms in the polynomial generators of degree two. Every Chern class restricts identically along the two maps by equality of characters. Thus none of the classes \(e^{p^j}\), \(j\ge0\), belongs to the Chern subring. This gives the even-dimensional qualification to the introductory statement on spin groups in \cite[p.~1]{KY}. It leaves the assertions of \cite[Theorem 1.1]{KY} unchanged.

\subsection{Exceptional groups at primes dividing the Weyl group order}

In type \(F_4\) at \(3\), there is a rank three elementary abelian subgroup \(E\) with normalizer acting as \(\SL_3(\F_3)\) \cite[Proposition 3.1]{KY}. Every nonzero element of \(E\) is conjugate to every other. An automorphism of determinant \(-1\) preserves these classes and is not induced by conjugation.

No elementary abelian subgroup of rank two gives a failure here. Commuting pairs in the simply connected compact group \(F_4\) are toral, by connectedness of the centralizer of one element \cite[Theorem 2.1]{Y}. In the coordinates of Section~\ref{planes}, reduction modulo three identifies the Weyl group with the entire orthogonal group of \(\sum_{i=1}^4 x_i^2\). Indeed the reduction is injective. For an integral matrix of prime order in its kernel, write \(I+3^a B\) in a lattice basis, with \(a\ge1\) and \(B\) nonzero modulo three. Expanding at the prime order gives a contradiction modulo \(3^{a+1}\) for order different from three and modulo \(3^{a+2}\) for order three. The form is split and the finite orthogonal group has order \(2\cdot3^2(3^2-1)^2=1152=|W(F_4)|\). A pointwise orbit match therefore induces an isometry on the image subspaces, and Witt's extension theorem supplies a single conjugator.

For the three \(E\) types the following table gives the remaining counterexamples. All are toral. In the indicated basis map the generators of \(C_p^2\) to \(x,y\) for the first map and \(x,z\) for the second. A string lists the coordinates in the node order of Section~\ref{slices}. Use the simple coroot basis for simply connected groups and the fundamental coweight basis in the row marked \(\ad\). The last column is the size of the orbit of \(y\) under \(W_x\).
\begin{equation}\label{modtable}
\begin{array}{c|r|c|c|c|r}
    &p&x&y&z&|W_x y|\\ \hline
 E_6&3&210120&100100&100001&36\\
 E_6^{\ad}&3&000001&001010&001011&60\\
 E_6&5&302034&020100&211121&24\\
 E_7&3&0020121&1010000&0010100&180\\
 E_7&5&0002343&2010210&2010120&360\\
 E_7&7&5315141&3100310&1300130&144\\
 E_8&3&12012000&10100000&10000010&270\\
 E_8&5&31400002&21112000&21010100&1200\\
 E_8&7&41560003&42112400&31202010&1440
\end{array}
\end{equation}
Each row satisfies
\[
              y+ax\sim_W z+ax\quad(a\in\F_p),
                   \qquad z\notin W_x y .
\]
We detail the short calculation, included in \texttt{verify.py}. For a simply connected row, let \(c\) be the highest root in simple-root coordinates and \(L\) the Cartan matrix. Take the least nonnegative coordinates of \(y+ax\) or \(z+ax\) for an initial integer column \(v\). Repeatedly perform the following operations.
\begin{enumerate}
\item If some entry of \(Lv\) is negative, take a most negative entry \(i\), breaking ties by the first index. Replace \(v_i\) by \(v_i-(Lv)_i\) and repeat.
\item Once \(Lv\ge0\), if \(h=c^{\mathsf t}Lv-p>0\), replace \(v\) by \(v-hc\) and repeat. Otherwise return \(v\).
\end{enumerate}
The first step moves within a finite orbit, increasing the sum of the coordinates. The second decreases the squared length by \(2ph\). These are the simple affine reflections for the alcove scaled by \(p\), so the returned point is the unique representative in that alcove. The two returned points agree for each \(a\). Applying this algorithm to \(x\) gives a point congruent to \(x\). Take the linear parts of just the simple affine reflections whose walls contain this point. They generate \(W_x\), because the affine point stabilizer is generated by those wall reflections and projects onto the stabilizer modulo \(p\). Starting from \(y\), close under these generators modulo \(p\). This gives the indicated orbit sizes and omits \(z\) in every row.

For the adjoint row the simple reflection on coweight coordinates is \(v\mapsto v-v_i L_{*,i}\). Close each \(y+ax\) under these six operations modulo three and check membership of \(z+ax\). Close the pair \((x,y)\) under the same operations acting simultaneously. Among pairs with first entry \(x\) the sixty second entries omit \(z\). This separate test accounts for the change of lattice at the central prime.

Scaling now gives element-conjugacy, and the toral criterion in Lemma~\ref{toral} for simultaneous conjugacy of torus-valued maps uses no order hypothesis. At the other odd primes the covering argument applies to central quotients of the exceptional groups.

\begin{proof}[Conclusion of the proof of Theorem~\ref{odd}]
The remaining exceptional primes are prime to the corresponding Weyl group order, so Theorem~\ref{prime} applies to each simple factor separately. The three exceptional planes there supply the other rank two witnesses. Together with the central and classical cases this gives condition \(2\) under condition \(3\), and the failure of condition \(1\) whenever condition \(3\) fails. Condition \(2\) implies condition \(1\) by Green and Leary. If the only obstruction is \(F_4\) at three, the \(F_4\) factors split off as direct factors since their centers are trivial. All other factors satisfy the positive assertion, so the rank two argument for \(F_4\) proves sharpness.
\end{proof}

\section{The cyclic kernel in simultaneous local comparison}\label{apps}

We return to the problem that led to these constructions. In \cite[Proposition 6.6]{X}, comparison on a simple compact factor is given on each cyclic subgroup, with the same Deligne map on both sides. The remaining conjugator must preserve the entire Deligne image and a connected torus. We retain both conditions. The following formulation also applies without a global source for the local data.

Let \(U\) be a simply connected compact simple group, \(W_U\) its Weyl group, and \(\sigma\colon\SU(2)\to U\) a continuous homomorphism. Let \(A\subset\Aut(U)\) be closed, fixing \(\sigma(\SU(2))\) pointwise, and suppose \(T=A^\circ\) is a central torus of \(A\). Set
\[
                 Q=A/T,\qquad C=U^T\cap Z_U(\sigma(\SU(2))).
\]
The action of \(A\) on \(C\) factors through \(Q\). The pointed kernel
\begin{equation}\label{sha}
     \mK(A,\sigma)=
      \ker\!\left(H^1(Q,C)\longrightarrow
              \prod_{a\in Q}H^1(\langle a\rangle,C)\right)
\end{equation}
consists of cocycles \(c\) admitting \(b_a\in C\) with
\(c(a)=b_a\,a(b_a^{-1})\) for every \(a\), modulo cohomology. Triviality of the class means one \(b\in C\) works for all \(a\).

\begin{theorem}\label{kernel}
Suppose \(\gcd(|Q|,|W_U|)=1\). Then \(Q\) is abelian. If \(Q\) has no quotient \(C_p^2\) with \(p\in\mathcal E(U)\), the kernel \eqref{sha} is trivial. Each excluded type and prime admits data with \(T=1\), trivial \(\sigma\), \(Q=C_p^2\) and nontrivial kernel.
\end{theorem}

\begin{proof}
The order of \(\Out(U)\) has prime factors dividing \(|W_U|\), by the simple diagrams. Thus \(A\) lies in \(U_{\ad}\). The group \(Z_{U_{\ad}}(T)\) is connected. Its quotient by \(T\) has the same Weyl group as this centralizer, a subgroup of \(W_U\). The finite group \(Q\) embeds in this quotient. Lemma~\ref{toral} puts \(Q\) in a torus, whose inverse image is a torus. Hence \(A\) and its full inverse image \(\widetilde A\) in \(U\) are toral. In the last assertion one may take the inverse image of a maximal torus under the central isogeny.

Write \(T_1=\widetilde A^\circ\). It maps onto \(T\) and \(\widetilde A/T_1\to Q\) has kernel of order dividing \(|Z(U)|\), with all prime factors dividing \(|W_U|\). Choose in this finite abelian group the primary components at primes dividing \(|Q|\). They map isomorphically to \(Q\). They lift to a finite subgroup \(D\subset\widetilde A\) mapping isomorphically onto \(Q\). Indeed lift each cyclic generator of order \(m\) and multiply by an element of \(T_1\) correcting its \(m\)-th power, using divisibility of \(T_1\). All lifts commute. Write \(d_a\) for the lift in \(D\) of \(a\in Q\).

Let \(S_0\) be the standard circle in \(\SU(2)\). The compact group
\[
                       L=Z_U(T_1\,\sigma(S_0))
\]
is connected, since the indicated product is a torus. For a class in \eqref{sha}, the two maps
\[
                     a\longmapsto d_a,\qquad
                     a\longmapsto c(a)d_a
\]
are homomorphisms to \(L\). Indeed \(D\) centralizes \(\sigma(\SU(2))\) by the action hypothesis, and \(a\) acts on \(C\) by conjugation by \(d_a\). The two values at \(a\) are conjugate by \(b_a\in C\subset L\). The Weyl group of \(L\) is parabolic in \(W_U\), so Theorem~\ref{prime} gives \(h\in L\) matching all of them at once.

It remains to ensure that the conjugator respects more than the circle. The two maps \(\sigma\) and \(h^{-1}\sigma h\) agree on \(S_0\) and take values in
\[
                         J=Z_U(T_1 D)^\circ .
\]
Here we use that \(c(a)d_a\) centralizes the full Deligne image and that \(\SU(2)\) is connected. Homomorphisms \(\SU(2)\to J\) with the same restriction to \(S_0\) are conjugate in \(J\). We recall the argument. In the complexified Lie algebra let \(H\) be the common neutral element and \(\mathfrak j_k\) the eigenspace of \(\ad H\) of weight \(k\). If \(E\) is the raising element of either triple, then
\(
                [\mathfrak j_0,E]=\mathfrak j_2
\)
by the weight strings for \(\mathfrak{sl}_2\). Thus its orbit under the connected complex centralizer of \(H\) is open in \(\mathfrak j_2\). The two open orbits coincide. The lowering element is unique for fixed \(H,E\), since \(\ad E\) is injective on \(\mathfrak j_{-2}\). This gives complex conjugacy of the homomorphisms, and polar decomposition gives a compact conjugator. The trivial circle gives only the trivial homomorphism.

Choose \(k\in J\) with \(k\sigma k^{-1}=h^{-1}\sigma h\). Now \(hk\) centralizes \(T_1\) and \(\sigma(\SU(2))\), so belongs to \(C\), and it still takes \(d_a\) to \(c(a)d_a\). This proves triviality in \eqref{sha}.

Conversely let \(f,g\) be the corresponding pair of plane maps in the given exceptional type from Section~\ref{planes}. Both \(F_4\) and \(E_8\) have trivial center. Put \(A=\Ad f(C_p^2)\), take trivial \(\sigma\), and put \(c(a)=g(a)f(a)^{-1}\). The cocycle is trivial on each cyclic subgroup. A common coboundary would conjugate \(f\) to \(g\).
\end{proof}

For the stabilizer Weil group of a factor in \cite{X}, \(Q\) is a quotient of that Weil group. Under the coprimality hypothesis one can therefore use Corollary~\ref{field} with the residue size of the stabilizer field. The criterion is independent of an automorphic multiplicity or an algebraicity hypothesis at infinity. It complements the comparison for algebraic factors and the multiplicity tests in \cite{N}. The examples in Theorem~\ref{kernel} concern the local group data. Occurrence of these data as an actual discrepancy between arithmetic tensor curves is a separate question.

\section*{Acknowledgment}
I asked Astra, an AI assistant from OpenAI, to study the arithmetic tensor curve and to look for problems beyond the published arguments. The local comparison in Paper X led to the question of which finite sources detect failure of simultaneous conjugacy. Astra selected Matringe's question and the problem at primes away from the Weyl group order, developed the constructions and proofs, wrote and ran the verification, and drafted the manuscript.

\end{document}